\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=29mm,top=28mm,bottom=29mm,headheight=14pt,headsep=7mm,footskip=12mm]{geometry}
\usepackage{microtype,booktabs,enumitem,fancyhdr,needspace,xcolor}
\definecolor{ink}{RGB}{21,65,81}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
pdftitle={Three rounds of search for a fixed number of excellent elements},
pdfauthor={Wei Wang},pdfsubject={Combinatorial search and extremal set theory},
bookmarksnumbered=true]{hyperref}
\setlist[enumerate]{leftmargin=2em,itemsep=3pt,topsep=4pt}
\setlist[itemize]{leftmargin=1.5em,itemsep=2pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[lemma]{Example}
\newcommand{\HH}{\mathcal H}

\newcommand{\one}{\mathbf 1}
\newcommand{\ceil}[1]{\left\lceil #1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\newcommand{\lgth}{\log_3}

\newcommand{\PP}{\mathbb P}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\symd}{\mathbin{\triangle}}
\newcommand{\rootvol}{\left(\binom{d+1}{2}n\right)^{1/3}}
\newcommand{\logvol}{\lgth\!\left[\rootvol\right]}
\newcommand{\calF}{\mathcal F}

\newcommand{\Ent}{\operatorname{Ent}_3}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\triad}{\{00,10,01\}}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries Three rounds of search for a fixed number\\[3pt]
of excellent elements\par}
\vspace{10pt}
{\large Wei Wang\par}
\vspace{3pt}
{\small Zhejiang University \enspace\textperiodcentered\enspace
\href{mailto:frozen2863@zju.edu.cn}{\nolinkurl{frozen2863@zju.edu.cn}}\par}
\vspace{4pt}
{\small 3 January 2027\par}
\end{center}
\begin{abstract}
An arbitrary subset of an \(n\)-element set is marked. A query asks
whether a specified set contains a mark. In three rounds of simultaneous
queries a deterministic strategy must exhibit \(d\) distinct marks or
report that fewer exist. For every fixed \(d\ge2\), the minimum worst-case
total number of queries is
\[
              3\rootvol+(d-1)\logvol+O_d(1).
\]
The minimum worst-case size of the largest batch is one third of this
expression up to a bounded error. One construction meets both bounds.
It uses ternary words and shifted columns to make the same queries
locate marks in one block and search the next. For the lower bound
we prove a local inequality for families with a prescribed transversal
number, using matching theory and entropy. Near equality forces a
single pair of queries with three nearly equiprobable incidence patterns.
For every strategy within a bounded additive error of either optimum,
one second batch exhibits this structure at each of \(d-1\) successive
stages of restriction.
\end{abstract}


\section{Introduction}

Let \(E\) be an unknown subset of \([n]=\{1,\ldots,n\}\). Its elements
are called \emph{excellent} or \emph{marked}. A query \(Q\subseteq[n]\)
returns one bit, \(\one_{\{Q\cap E\ne\varnothing\}}\). A deterministic
strategy chooses a list of queries in each round using only the answers
from earlier rounds. Queries in a list may overlap arbitrarily. The
strategy must return \(d\) distinct elements of \(E\) if \(|E|\ge d\),
and report insufficiency otherwise. It must work also for \(E=\varnothing\)
and \(E=[n]\).

Write \(k_i(E)\) for the number of queries in round \(i\), padding an
early finish with empty batches. We study
\[
 M_{3,d}(n)=\min_{\mathcal A}\max_E\sum_{i=1}^3 k_i(E),\qquad
 K_{3,d}(n)=\min_{\mathcal A}\max_{E,i} k_i(E),
\]
where the minima range independently over correct strategies. Computation
between rounds is free. In particular, decoding may use exhaustive search.

Katona~\cite[Theorem~3.9]{kat} determined the two-round cost of finding
one excellent element. Gerbner and Vizer~\cite[Theorem~2 of the 2016
preprint]{gv} considered general numbers of rounds and requested elements.
For three rounds their lower and upper bounds have leading terms
\(3(dn)^{1/3}\) and \(3(d^2n)^{1/3}\), respectively. The leading term
was determined in~\cite[Theorem~1]{first}. For three rounds the
coefficient inside the root is \(1+2+\cdots+d\). The error in that
result is bounded below by a constant and above by \(O_d(\log n)\)
for fixed \(d\).

\Needspace{12\baselineskip}
\begin{theorem}\label{th:main}
For each fixed integer \(d\ge2\), as \(n\to\infty\),
\begin{equation}\label{eq:two}
\begin{aligned}
 M_{3,d}(n)&=3\rootvol+(d-1)\logvol+O_d(1),\\
 K_{3,d}(n)&=\rootvol+\frac{d-1}{3}\logvol+O_d(1).
\end{aligned}
\end{equation}
The two upper estimates are attained by the same family of strategies.
\end{theorem}

Write
\[
          W=\sum_{h=1}^d h=\binom{d+1}{2},\qquad
          p=(Wn)^{1/3}.
\]
We call \(W\) the \emph{sum of the block weights} and \(p\) the
\emph{baseline batch size}. The latter is the common leading term of
\(K_{3,d}(n)\) and \(M_{3,d}(n)/3\). Actual batch sizes are integers.
For fixed \(d\), the coefficient of \(\log_3 n\) in the total cost
is \((d-1)/3\), since \(\lgth p=(\lgth n+\lgth W)/3\).

For \(d=2\) the result is the three-round case of~\cite[Theorem~1]{two},
which treats two marks in any fixed number of rounds. The first new
case here is
\[
 M_{3,3}(n)=3(6n)^{1/3}+2\lgth\big((6n)^{1/3}\big)+O(1).
\]
For one mark the product criterion in~\cite[Corollary~3.3]{first}
gives a bounded remainder already after the leading term.
Related partial detection problems are studied in~\cite{partial,bh}.
For instance, the randomized non-adaptive bounds
in~\cite[Theorems~1 and~2]{partial} impose a success probability
on inputs with at least the requested number of marks.

\subsection{Where the factor \texorpdfstring{\(d-1\)}{d-1} comes from}

Think of a first batch that partitions the ground set into blocks.
Retain up to \(d\) positive blocks. If the first few each yield a
single mark, the requests on entering successive blocks are
\(d,d-1,\ldots,1\). A block entered with request \(h\) can use rows
of about \(p/h\) points, so that the last batch can scan \(h\) such
rows. These are the weights in \(W\).

There are \(d-1\) transitions between blocks. At each transition we
would like to locate one mark in a row of the preceding block without
losing the budget needed to search the next block. A pair of tests
can distinguish three symbols by incidence \(00,10,01\). Put the
same set from the next block into both tests. A negative answer
clears that set. Two positive answers guarantee either a mark in
the added set or two distinct marks in the row. The pair thus does
part of the next block's work. We show that its net cost can be
kept to one query per ternary digit. About \(\lgth p\) digits suffice.

For two marks the paired queries of~\cite{two} handle a single
transition in three rounds. Here all transitions must fit in one
simultaneous batch. Several marks can imitate a single word, and a positive answer
can be counted twice if two parts of the decoding procedure rely on
the same point. Section~\ref{sec:example} illustrates the latter
obstruction for \(d=4\). Sections~\ref{sec:layout}--\ref{sec:finish}
resolve both difficulties.

\subsection{Why arbitrary queries cannot do better}

Our lower bound recovers \(d-1\) stages inside a single second batch,
without assuming a partition. In each of these stages a nonempty set must
contain a mark, while further requirements concern points outside it.
A restriction fixes several answers, retains points of a common
incidence pattern inside, and deletes some outside points. The key
quantity is the number of answers fixed less the amount of outside
work accomplished, measured in query units.

The local theorem below relates this cost to the shrinkage of the
inside set. Its proof in Section~\ref{sec:localproof} uses a maximum
matching to separate parts of a family and three independent samples
to bound the entropy of a pattern. Section~\ref{sec:lower} first
uses the theorem to prove the lower bounds and a stability result.
The construction can also be read independently, starting in
Section~\ref{sec:example}.

\section{A local theorem for sets with large transversal number}\label{sec:local}

Let \(A,B\) be disjoint finite sets, with \(A\ne\varnothing\).
Let \(Q_1,\ldots,Q_j\) be nonempty subsets of \(A\cup B\), indexed
even when some coincide. The \emph{transversal number} of a family is
the minimum size of a set meeting each member. Fix an integer
\(e\ge1\) and a real \(L>0\). Suppose \(j>e\), and assume
\begin{equation}\label{eq:localhyp}
 \tau(\{A,Q_1,\ldots,Q_j\})\ge e+1,\qquad
 \left|\bigcup_{i\in S}(Q_i\cap B)\right|\le L
             \quad (|S|\le3e).
\end{equation}
Give \(A\) any probability distribution. If \(x\) is drawn from it,
write \(T=\{i:x\in Q_i\}\). The incidence of \(x\) on \(S\) is
\(T\cap S\). Put
\[
 u(S)=\frac{e}{L}\left|\bigcup_{i\in S}(Q_i\cap B)\right|,
 \quad v(S,D)=|S|-u(S\setminus D),\quad
 \pi(S,D)=\PP(T\cap S=D)
\]
for \(D\subseteq S\subseteq[j]\). Here \(u\) measures outside coverage
in units of \(L/e\). To realize pattern \(D\), keep its class in \(A\),
require this class to be hit, and remove the outside traces of the
negative queries in \(S\setminus D\). This fixes all \(|S|\) answers
at \emph{net cost} \(v(S,D)\). Define the \emph{score} of the pattern
as the net cost minus the logarithmic shrinkage,
\[
              v(S,D)+\lgth\pi(S,D).
\]
We call the pattern admissible if \(1\le |S|\le3e\),
\(\pi(S,D)>0\) and \(v(S,D)\ge\delta_e:=1/(30000e)\).
Write \(\sigma\) for the maximum admissible score. Such patterns exist
by taking \(\min(j,3e)\) indices and using \(u(S)\le e\).

\begin{theorem}[Local inequality and stability]\label{th:local}
Under~\eqref{eq:localhyp}, \(\sigma\ge0\). If \(\sigma<\delta_e\),
then \(j=e+1\) and, after relabelling, only \(Q_1,Q_2\) meet \(A\).
Their incidence patterns on \(A\) are precisely \(\triad\), each
of positive probability. In \(B\) the union of their traces and
the remaining \(e-1\) traces are pairwise disjoint.
Writing \(\pi_D\) for the three probabilities and \(B_i=Q_i\cap B\),
we have
\begin{equation}\label{eq:dist}
 \sum_{D\in\triad}|\pi_D-1/3|
 +\sum_{i=1}^{e+1}\left|\frac{e|B_i|}{L}-1\right|
 +\frac eL |B_1\symd B_2|\le28\sigma .
\end{equation}
Every admissible pattern of nonnegative score selects exactly one
of the three classes, with \(|v(S,D)-1|\le6\sigma\).
\end{theorem}

\begin{example}[Sharpness]\label{ex:sharp}
Give three classes \(A_0,A_1,A_2\) mass \(1/3\) each. For disjoint
outside sets \(C_1,\ldots,C_e\) of the same positive size, let
\(L=e|C_1|\) and take the queries
\[
       A_1\cup C_1,\quad A_2\cup C_1,\quad C_2,\ldots,C_e .
\]
The last \(e-1\) queries require \(e-1\) points, and \(A\) and the
first two queries together require two more. Every positive-probability
pattern of positive cost has cost one and probability \(1/3\).
Thus \(\sigma=0\), and the base three in
\(\pi(S,D)\ge3^{-v(S,D)}\) cannot be reduced.
\end{example}

\section{The lower bound and stability in one second batch}\label{sec:lower}

We work throughout with a fixed \(d\ge2\), and use \(W=\binom{d+1}2\)
and \(p=(Wn)^{1/3}\). A set required to contain at least one mark
will be called a requirement. After a history, remove all points in
negative queries and intersect the positive queries with what remains.
Every subset meeting these requirements is feasible. We will sometimes
restrict the input further. When fixing a point as marked, we may
simulate any query meeting it by supplying the answer one. Such a query
may be replaced by an empty query whose answer is ignored. With one
fixed mark the request drops by one, since any correct output contains
at most one copy of that point.

\subsection{Two elementary bounds}

The following arguments specialize the terminal and single-history
bounds of~\cite[Sections~2 and~3]{first}. We give details because
we will repeatedly use them partway through a simultaneous batch.

\begin{lemma}[Last batch]\label{lem:last}
Let the input be an arbitrary subset of a finite set \(U\) meeting
a family \(\HH\) of nonempty requirements. If a final batch of at most
\(m\) queries suffices to find \(a\) marks or report insufficiency,
there exists \(P\subseteq U\) of size at most \(m\) such that
\[
 |U\setminus P|\ge a
 \quad\Longrightarrow\quad
 \tau\big(\{H\in\HH:|H\setminus P|\le1\}\big)\ge a .
\]
\end{lemma}
\begin{proof}
Starting with \(P=\varnothing\), whenever a final query has just one
point outside \(P\), add that point. Each query contributes at most
once. Suppose \(Z=U\setminus P\) has at least \(a\) points and a set
\(T\) of fewer than \(a\) points hits all the indicated requirements.
The input \(Z\cup T\) is feasible. Removing any \(x\in Z\setminus T\)
leaves it feasible, since the other requirements each meet \(Z\)
at least twice. The last answers are unchanged as well. Only points
of \(T\) can be returned with certainty, a contradiction.
\end{proof}

\begin{lemma}[Two batches]\label{lem:coarse}
Let \(b_i\) be the minimum union size of \(i\) distinct indexed
requirements in \(\HH\), using \(|U|\) if there are too few.
If \(k\) queries followed by at most \(m\) queries suffice for a
request of \(e\ge1\) marks, then
\begin{equation}\label{eq:coarse}
                  \sum_{i=1}^e b_i\le(k+e)(m+e).
\end{equation}
\end{lemma}
\begin{proof}
Induct on \(k+e\). We may assume \(|U|>m+e\). Consider the answers
for which every nonempty current query is positive. Add those queries
to \(\HH\) and apply Lemma~\ref{lem:last} to the resulting last batch.
Call the sets with at most one point outside \(P\) narrow. Their
transversal number is at least \(e\), so there are \(e\) narrow sets
with distinct representatives. Indeed, repeatedly take a set missed
by the points already chosen and select one of its points.

The union \(X\) of these \(e\) sets has \(e\le|X|\le m+e\).
Say \(c\) of them are current queries and \(t\) old requirements
in total lie inside \(X\). Then \(c+t\ge e\). If \(t\ge e\) we
are done, since each \(b_i\le|X|\). Otherwise fix exactly \(t\)
marked points in \(X\) meeting all \(t\) contained requirements.
This is possible by choosing witnesses and adding points if necessary.
Discard all requirements satisfied by these marks and remove \(X\)
from the rest. The surviving requirements are nonempty.

The \(c\) queries in \(X\) have fixed answers. The reduced problem has
\(k-c\) current queries and request \(e-t\). Its minima satisfy
\(b'_i\ge b_{i+t}-|X|\), by adjoining the \(t\) contained requirements.
This holds also for the fallback \(|U\setminus X|\). Since \(b_i\le|X|\)
for \(i\le t\), induction gives
\[
  \sum_{i=1}^e b_i\le e|X|+(k-c+e-t)(m+e-t)\le(k+e)(m+e).
\]
When \(k=0\) we necessarily had \(t\ge e\).
The induction decreases \(k+e\) by at least \(e\). The all-positive
answers were used to obtain \(X\) only. The strategy on the restricted
inputs still uses the original current list.
\end{proof}

\subsection{Choosing the history}

Let a correct strategy have total cost at most
\begin{equation}\label{eq:budget}
              S\le 3p+(d-1)\lgth p+C
\end{equation}
on every input, for a fixed \(C\ge0\). For a lower bound it suffices
to take \(C=0\), since larger costs already satisfy the desired bound.
All constants below may depend on \(d,C\).

If the first batch has \(q\) queries, put \(y=\floor{n/(q+d)}\).
While a nonempty sublist of the remaining queries has union of
size less than \(y\) times its length, answer that sublist negatively
and delete its union. Each time, the remaining universe has at least
\(y\) times the remaining list length plus \(dy\) points.
For large \(n\), \(y>0\) by~\eqref{eq:budget}. Marking the entire
remainder makes all the remaining queries positive. Fix this first
history. For \(1\le i\le d\), both the universe and each union of
\(i\) positive requirements have size at least \(iy\).

Write \(k\) for the size of the resulting second batch, \(m\) for
the maximum last batch size over inputs with this first history, and
\[
                    L=m+3d+2.
\]
The allowance beyond \(m\) lets us use the outside bound in
\eqref{eq:localhyp} for up to \(3d\) queries. We have \(q+k+m\le S\)
and, by~\eqref{eq:coarse},
\[
  Wy\le(k+d)L,\qquad
  p^3\le(q+d)W(y+1)\le(q+d)(k+d+W)L .
\]
Each of the three factors in the last product is \(O(p)\), so all
are of order \(p\) and \(y\) is of order \(p^2\). In fact each
factor is \(p+O(\sqrt{p\ln p})\). To see this, their mean is at
most \(p+O(\ln p)\), and replacing two factors by their average
increases the product by one quarter of their squared difference
times the third factor. The increase is at most \(O(p^2\ln p)\).

\subsection{Successive restrictions}\label{sec:stages}

We start with the remaining universe \(B\) and request \(e=d\).
At each later stage there is also a nonempty set \(A\) disjoint from
\(B\) that must be hit. The request is then \(e+1\) marks in
\(A\cup B\). The other requirements lie in \(B\). At entry to a
stage, suppose \(|B|\) and every union of \(i\) old requirements
in \(B\) are at least
\begin{equation}\label{eq:profile}
                   a+(i-1)y\qquad(1\le i\le e),\qquad a\ge y/2.
\end{equation}
Initially \(a=y\). Let \(k_e\) count the remaining second queries,
and set
\[
    \Psi_e=ea+\binom e2y,\qquad \Delta_e=k_e-\Psi_e/L .
\]
Thus \(\Psi_e\) sums the lower bounds in~\eqref{eq:profile} and
\(\Delta_e\) is the excess of the remaining query count over this
sum in units of \(L\). Fixing exactly one mark in \(A\) when present
and applying Lemma~\ref{lem:coarse} gives \(\Delta_e\ge-e\). Initially
\begin{equation}\label{eq:slack}
 \Delta_d=k-Wy/L\le k-\frac{p^3}{(q+d)L}+\frac WL
 \le k+q+d+L-3p+\frac WL\le(d-1)\lgth p+O(1).
\end{equation}
The middle inequality is the arithmetic--geometric mean inequality
for \(q+d,L,p^3/((q+d)L)\).

In a stage, keep restricting the current sets until \(B\) or one of
its old requirements has size at most \(4L\). At each step before
stopping consider the input marking all points still available.
The hypothetical last batch gives a set \(P\) as in
Lemma~\ref{lem:last}. None of the old requirements in \(B\) is
narrow. Let \(J\) consist of the nonempty unprocessed second queries
that are narrow on the current universe, and put \(j=|J|\). Their
union on any \(b\) indices has at most \(m+b\) points. With \(A\)
present, the family consisting of \(A\) and these \(j\) queries has
transversal number at least \(e+1\), whether or not \(A\) is narrow.
Without \(A\) the queries alone have transversal number at least \(e\).
In both cases \(j\ge e\).

At a step fixing \(b\) answers and deleting \(z'\) points of \(B\),
charge the net cost \(b-ez'/L\). There are three rules.
\begin{enumerate}
\item In the initial stage choose any \(e\) queries of \(J\), answer
them negatively and remove their union. The cost is nonnegative.
\item With \(A\) present and \(j=e\), all \(e+1\) sets including
\(A\) must be narrow and pairwise disjoint. Otherwise fewer than
\(e+1\) points suffice to hit the narrow family.
Answer all \(e\) queries negatively. Since \(z'+|A|\le m+e+1\le L\),
the cost is at least \(e|A|/L\). Call this an ordinary step.
\item With \(A\) present and \(j>e\), use Theorem~\ref{th:local}
on \(J\), with uniform measure on \(A\), and take a maximizing
pattern. Retain just its class in \(A\) and require it to be hit.
Delete from \(B\) the union of the negative outside traces. This
is a split step. Its cost \(v\) is at least \(\delta_e\) and equals
\(-\lgth\pi+\sigma\), where \(\pi\) is the retained fraction.
\end{enumerate}
All answers at the selected indices are now determined, with positive
answers guaranteed by the retained class. We remove only those indices.
Each step removes at least one query and at most \(L\) outside points.
Until the stopping condition holds, the argument always supplies a
further step. At stopping, the triggering set has size in \((3L,4L]\).
In particular all the surviving requirements can still be met.

\subsection{Passing from \texorpdfstring{\(e\) to \(e-1\)}{e to e-1}}

Let \(c,z\) be the number of queries removed and the total number of
outside points deleted in this stage. Its cost \(V_e=c-ez/L\)
is nonnegative and \(z\ge a-4L\). Fix a single mark in the final
\(A\) if present, making every other point of that set unmarked.
For the external request of \(e\) marks, each minimum union size
is at least \(a+(i-1)y-z\), and the first is also nonnegative.
The sum is therefore at least \(\Psi_e-ez+z-a\). Applying
Lemma~\ref{lem:coarse} gives
\begin{equation}\label{eq:overshoot}
                V_e+(z-a)/L\le\Delta_e+e.
\end{equation}
If \(\Delta_e=O(\ln p)\), we obtain \(V_e=O(\ln p)\) and
\(z=a+O(L\ln p)\).

For \(e>1\), the universe cannot be the triggering set since it
started with at least \(a+y\) points. Make a triggering old requirement
the new internal set \(A\). Remove it from \(B\) and require all
other old sets to be hit in the new \(B\). For a union of \(i\)
of them, adjoin the triggering requirement before taking the old
lower bound for \(i+1\). This gives~\eqref{eq:profile} at the next
stage with
\[
              a'=a+y-z-4L>y/2 .
\]
The same estimate holds for the remaining universe. In particular
these stronger requirements define a nonempty family of inputs.
The new request is \(e\) marks with the new \(A\) required to be hit,
so the external parameter decreases by one. We keep the remaining
list of second queries, simulating any answers forced by fixed marks.
Since \(k_{e-1}=k_e-c\), direct substitution yields
\begin{equation}\label{eq:telescope}
 \Delta_{e-1}=\Delta_e-V_e-(z-a)/L+4(e-1)
                         \le\Delta_e-V_e+4e.
\end{equation}
For \(e=1\) put \(\Delta_0=k_1-c\ge0\). The last inequality still
holds by \(z\ge a-4L\). Thus~\eqref{eq:slack} and induction justify
the assumed bound on each \(\Delta_e\), and give
\begin{equation}\label{eq:totalcost}
             \sum_{e=1}^d V_e\le\Delta_d+O_d(1).
\end{equation}
The restrictions are a proof device. No questions have been chosen
in response to answers within the second batch.

\subsection{The cost of one stage}

At each stage \(e<d\) we have \(z\ge y/2-4L\), of order at least
\(L^2\). The split steps number \(O_d(\ln p)\) by the lower bound
\(\delta_e\) on their cost. Each step deletes at most \(L\) outside
points, so at least a constant times \(L\) ordinary steps occur.
Let \(x_e=\sum(-\lgth\pi)\) be the total logarithmic shrinkage at
the splits, and \(E_e=\sum\sigma\) the sum of their scores.
The internal set started with more than \(3L\) points. Throughout
the stage it contains at least \(3L\,3^{-x_e}\) points. The ordinary
steps therefore give, for some constant \(c_0>0\),
\begin{equation}\label{eq:stage}
                 V_e\ge x_e+E_e+c_0L3^{-x_e}.
\end{equation}
Subtract \(\lgth L\) and put \(t=x_e-\lgth L\). The function
\(t+c_0 3^{-t}\) is bounded below and tends to infinity at both ends
of the real line. As \(\lgth L=\lgth p+o(1)\), summing gives
\[
             (d-1)\lgth p-O(1)\le\Delta_d
                         \le S-3p+O(1)
\]
by~\eqref{eq:totalcost} and~\eqref{eq:slack}. This proves the total
lower bound of Theorem~\ref{th:main}. The peak lower bound follows
from \(M_{3,d}(n)\le3K_{3,d}(n)\).

\Needspace{12\baselineskip}
\begin{theorem}[Structure of a near-optimal second batch]\label{th:structure}
Fix \(d\ge2\) and \(w\ge0\). For all sufficiently large \(n\), let a
correct strategy have worst-case total at most \(M_{3,d}(n)+w\) or
worst-case peak at most \(K_{3,d}(n)+w\).
There is a feasible first history such that the single second batch
on this history admits the stages just described. In each stage
\(e=d-1,\ldots,1\), call a split good if \(\sigma<\delta_e\).
There are \(\lgth p+O_{d,w}(1)\) good splits and \(O_{d,w}(1)\)
other splits. The pairs of Theorem~\ref{th:local} at the good splits
use distinct query indices within that stage. The sum of the left
side of~\eqref{eq:dist} over all its good splits is \(O_{d,w}(1)\),
using the current sets at each split.
\end{theorem}
\begin{proof}
By the upper bounds proved below, either hypothesis implies
\eqref{eq:budget} for some \(C=C(d,w)\). The bounded upper slack in
\eqref{eq:slack} and the two-sided growth of \(t+c_0 3^{-t}\)
in~\eqref{eq:stage} imply
\[
          x_e=\lgth p+O_{d,w}(1),\qquad
          \sum_{e<d} E_e=O_{d,w}(1).
\]
Each exceptional split uses at least \(\delta_e\) of the score sum,
and its logarithmic shrinkage is at most \(v\le3e\). Each good split
has shrinkage \(v-\sigma=1+O(\sigma)\), by Theorem~\ref{th:local}.
This gives the count and, by~\eqref{eq:dist}, the aggregate error.
After a good split both members of its pair are constant on the
retained class, even if only one was used. Neither can participate
in a later good pair while the internal set only shrinks.
\end{proof}

Ordinary steps are not counted as exceptional splits. The theorem
asserts disjointness of the pairs within each stage. At a change of
stage the internal set is replaced. The common object across stages
is the actual second list, with the restrictions made in succession.

\section{Proof of the local theorem}\label{sec:localproof}

We return to the finite sets of Section~\ref{sec:local}. The proof
has two tasks. We first force a partition of the queries into exactly
\(e\) groups, each with a common point. We then show that just one
group can have two members and the remaining groups are singletons.
The second task will also give the quantitative bounds.

\subsection{Bounds on individual patterns}

It suffices to consider \(\sigma<\delta_e\). Set
\(\delta=\delta_e\), \(\rho=\max(\sigma,0)\) and
\(\lambda=3^\rho=1+\eta\). Thus \(\eta\le2\rho\) and
\(\lambda<1.0001\). For every admissible pattern,
\begin{equation}\label{eq:upperpi}
                   \pi(S,D)\le\lambda 3^{-v(S,D)}.
\end{equation}
In particular the marginal probability \(p_i=\PP(i\in T)\) is at
most \(\lambda/3\), by taking a single positive query. If \(j\ge3e\),
choose \(3e\) indices. Every pattern has cost at least \(2e\), and
one has probability at least \(2^{-3e}\). This gives
\(\sigma\ge e(2-\lgth 8)>\delta\). Henceforth write \(j=e+\ell<3e\),
so the entire outside union has size at most \(L\).

For a nonempty set \(S\) of indices put \(f(S)=|S|-u(S)\), the cost
of an all-zero pattern. Every pattern on \(S\) costs at least \(f(S)\).
Whenever \(f(S)\ge\delta\), we have
\begin{equation}\label{eq:atom}
    \max_D\pi(S,D)\le3^{\rho-f(S)},\qquad
    \Ent(T\cap S)\ge f(S)-\rho ,
\end{equation}
where \(\Ent\) denotes Shannon entropy to base three. The entropy
bound follows by averaging the negative logarithms of the positive
probabilities. In particular at least \(3^{f(S)-\rho}\) patterns occur.

\subsection{Separating parts by a maximum matching}\label{sec:matching}

Partition the indices into as few nonempty groups as possible, each
group having a common point in \(A\cup B\). Among such partitions
minimize the number of singleton groups. Write \(s_0\) for the
total saving \(\sum_P(|P|-1)\), summed over groups \(P\), and let
\(h=\ell-s_0\). Choosing one witness per group and a point of \(A\)
gives \(j-s_0+1\ge e+1\), so \(h\ge0\). In any partition with
saving \(s_0\) the following holds.
\begin{equation}\label{eq:pressure}
 \begin{gathered}
 \text{Any \(k\ge1\) points of \(A\) together cover at most
 \(h+k-1\) whole groups.}
 \end{gathered}
\end{equation}
Indeed, if they cover \(b\) groups, they hit \(A\) and we need at
most \(j-s_0-b\) further points. Repetitions among the \(k\) points
are allowed. We will rule out \(h\ge1\). Assume this inequality
until Section~\ref{sec:rigidity}.

Let \(K\) be the union of the index groups of size at least three.
On the remaining indices form a graph, joining two if their queries
meet anywhere in \(A\cup B\). The two-element groups form a maximum
matching, since enlarging that matching would increase the saving.
Replacing it by any maximum matching preserves both optimization
criteria.

Let \(D\) be the vertices that some maximum matching leaves exposed,
\(X=N(D)\setminus D\), and \(C\) the other vertices of the graph.
No query indexed by \(D\) meets one indexed by \(K\). Otherwise
expose the first vertex, say \(i\), and take a group \(P\) of size
at least three containing a neighbor \(z\) of \(i\). Replace
\(\{i\},P\) by \(\{i,z\},P\setminus\{z\}\). This preserves the
saving and reduces the number of singletons.

We use the Gallai--Edmonds structure theorem
\cite{west}, in the form of~\cite[Proposition~2.3]{ge}.
Every maximum matching pairs up \(C\) internally, matches each
vertex of \(X\) into a distinct component of the graph induced
by \(D\), and pairs up all but one vertex internally in each such
component. That one vertex is either exposed or matched to \(X\).

Delete \(X\). Take \(K\cup C\), if nonempty, as one part and each
component of \(D\) as another part. For each part \(Y\) there is a
partition into groups with at most one singleton that extends to a
partition with saving \(s_0\). For \(K\cup C\) keep the large groups
and an internal perfect matching of \(C\). For a component of \(D\)
take a maximum matching exposing a vertex in this component.
Different components may use different maximum matchings. Thus
\eqref{eq:pressure} applies to the groups of each part separately.

Write \(s_Y\) for the saving within \(Y\). We have
\(s_0=|X|+\sum_Y s_Y\). Queries in different parts have disjoint
unions, both inside and outside, by construction and the separation
of \(D\) from \(K\). Hence
\begin{equation}\label{eq:pieces}
 \sum_Y\PP(T\cap Y\ne\varnothing)\le1,\qquad
 \sum_Y f(Y)= f([j]\setminus X)\ge\ell-|X|
                   = h+\sum_Y s_Y=:F.
\end{equation}

\subsection{Locating a part with large cost}

Suppose first that \(\sum_Y s_Y=0\). The remaining indices \(I\)
are pairwise disjoint as queries, and \(f(I)\ge1\). Put
\(u_i=u(\{i\})\), \(x_i=1-u_i\). Consider \(i\) with \(x_i\ge\delta\).
The singleton negative answer and the marginal bound give
\[
  1-\lambda/3\le1-p_i\le\lambda\,3^{-x_i},
  \qquad 3^{-u_i}\le\lambda/(3-\lambda).
\]
On \(I\) the pattern \(\{i\}\) has probability \(p_i\) and cost
\(f(I)+u_i\). Consequently
\[
         p_i\le\frac{\lambda^2}{3(3-\lambda)}<0.1668.
\]
If \(x_i\ge1/6\), then \(p_i\ge1-\lambda3^{-1/6}>0.1668\).
Thus \(x_i<1/6\). By concavity on \([0,1/6]\),
\[
 p_i\ge1-3^{-x_i}-\eta\ge6(1-3^{-1/6})x_i-2\rho
                         >1.001x_i-2\rho .
\]
The strict numerical bounds follow from \(\lambda<1.0001\) by
raising to the sixth power. Summing over these indices gives
\(\sum_{i\in I} p_i>1.001(1-3e\delta)-6e\rho>1\), a contradiction.

We may therefore assume \(F\ge2\). Put \(y_Y=f(Y)-\rho\) when
\(f(Y)\ge\delta\), and \(y_Y=0\) otherwise. By~\eqref{eq:atom}
applied to the empty pattern and by~\eqref{eq:pieces},
\[
             \sum y_Y\ge F-10^{-4},\qquad
             \sum(1-3^{-y_Y})\le1.
\]
Some \(y_*=y_{Y_*}\) exceeds \(\lgth 2\), since otherwise the chord
of \(1-3^{-y}\) on \([0,\lgth 2]\) gives \(\sum y_Y\le2\lgth 2\).
For the sum \(w\) of the other terms,
\[
  1-3^{-w}\le\sum_{Y\ne Y_*}(1-3^{-y_Y})\le3^{-y_*},
  \qquad w\le-\lgth(1-3^{-y_*})<\lgth 2 .
\]
If \(F=2\), this first gives \(y_*>4/3\), then \(w<\lgth(4/3)<0.27\),
then \(y_*>5/3\) and \(w<\lgth(6/5)<0.17\). Thus \(y_*>1.8\).
But \(h=1\) and \(\sum s_Y=1\). The part has at most one pair
and one singleton. On three vertices the full pattern is forbidden
by~\eqref{eq:pressure}. There are at most seven patterns, contradicting
\(7<3^{1.8}\).

If \(F\ge3\), then \(y_*>7/3\), so \(3^{-y_*}<2/25\) and
\(w<\lgth(25/23)<0.077\). Writing \(s=s_{Y_*}\), we conclude
\begin{equation}\label{eq:focus}
      y_*>s+h-0.08,\qquad
      \max_D\pi(Y_*,D)\le3^{-y_*},\qquad \Ent(T\cap Y_*)\ge y_*.
\end{equation}
We next contradict these bounds using only the groups in \(Y_*\).

\subsection{One unit of slack}

Suppose \(h=1\). By~\eqref{eq:pressure}, one point of \(A\) fills
at most one group, and two points together fill at most two. Here
a group is filled if the points meet every query of the group.
List the nonsingleton groups in \(Y_*\) as \(P_i\) of sizes \(g_i\),
so \(s=\sum_i(g_i-1)\). A pattern filling none of these groups
has at most \(2^{g_i}-1\le3^{g_i-1}\) choices on each. With a possible
singleton this gives at most \(2\cdot3^s\) patterns.

Let \(\calF_i\) consist of the distinct patterns on \(Y_*\) filling
\(P_i\). These leave the singleton empty if it exists. Call a group
active if \(\calF_i\ne\varnothing\), write \(b\) for the number of
active groups and \(t_i=|\calF_i|/3^s\). We have
\(t_i\le3^{1-g_i}\le1/3\). For two distinct active groups \(i,j\),
consider any third active group \(k\). No trace of \(\calF_i\) on
\(P_k\) can be complementary to a trace of \(\calF_j\), since the
two patterns together would fill at least three groups. The sum of
the two projection sizes is at most \(2^{g_k}\), so their product
is at most \(2^{2g_k-2}\). Relative to \(3^{2(g_k-1)}\) this costs
a factor at most \(4/9\). Bound each family size by the product of
its projection sizes. The groups \(i,j\) contribute factors at most
\(1/3\) each, and the inactive groups at most one each. Therefore
\[
                t_i t_j\le \tfrac19(4/9)^{b-2}.
\]
This implies \(\sum_i t_i\le2/3\). Indeed the case \(b\le2\)
is immediate. For \(b\ge3\), let \(a=(2/3)^{b-2}/3\) and
\(z=\max_i t_i\). If \(z\le a\) use \(ba\le2/3\). On
\([a,1/3]\) the bound \(z+(b-1)a^2/z\) is convex, with endpoint
values \(ba\) and \((1+(b-1)(4/9)^{b-2})/3\). Both are at most
\(2/3\) at \(b=3\) and decrease thereafter. The number of patterns
is at most
\[
                  (2+2/3)3^s=\tfrac89 3^{s+1}<3^{s+1-0.08},
\]
contrary to~\eqref{eq:focus}.

\subsection{Two or more units of slack}

Suppose \(h\ge2\). For the binary entropy
\(H(x)=-x\lgth x-(1-x)\lgth(1-x)\), with \(0\log 0=0\), we use
\begin{equation}\label{eq:ent}
 H(x)\le0.3+0.4\big(1-(1-x)^3\big)+\eta/3
                         \qquad(0\le x\le\lambda/3).
\end{equation}
Indeed, subtract \(0.4(1-(1-x)^3)\) from \(H(x)\). The resulting
function is strictly concave since \(2.4x(1-x)^2\ln3<1\). At \(1/3\)
its derivative is \(\lgth 2-8/15\in(0,1)\) and its value is
\(1-(2/3)\lgth 2-38/135<0.3\), using \(2^{180}>3^{113}\).
The tangent there proves~\eqref{eq:ent}.

Sample three points of \(A\) independently. Denote by \(r_P\) the
probability that together they fill group \(P\). The probability of
hitting query \(i\) at least once is \(1-(1-p_i)^3\). For a pair
\(P=\{i,j\}\) these two probabilities sum to at most \(1+r_P\).
Thus \(H(p_i)+H(p_j)\le1+0.4r_P+2\eta/3\). The possible singleton
contributes at most \(0.3+0.4r_P+\eta/3\). For a group of size
\(g\ge3\) the elementary bound \(g\lgth 2\le g-1\) suffices.
Entropy subadditivity and~\eqref{eq:pressure} now give
\[
 \Ent(T\cap Y_*)\le s+0.3+0.4\sum_P r_P+e\eta
   \le s+0.3+0.4(h+2)+2e\delta<s+h-0.08 .
\]
Here we used \(j<3e\). This contradicts~\eqref{eq:focus} and
finishes the exclusion of \(h\ge1\).

\subsection{The single pair and its error bound}\label{sec:rigidity}

Now \(h=0\), so there are \(e\) groups with total saving \(\ell\).
No point of \(A\) fills even one group, by~\eqref{eq:pressure}.
Since \(f([j])\ge\ell\), each full pattern has probability at most
\(\lambda 3^{-\ell}\). A group of size \(g\ge3\) would contribute
at most \(2^g-1\le(7/9)3^{g-1}\) possibilities, leaving at most
\((7/9)3^\ell\) patterns overall. This is too few. Two pairs would
give the same deficit. Of their nine combinations, at most one of
\((10,10),(01,01)\) and at most one of \((10,01),(01,10)\) can
occur, since two points together cannot fill two groups.

As \(\ell\ge1\), exactly one pair remains, say \(1,2\). All three
of its possible patterns must have positive probability. The outside
sets of different groups are disjoint. Indeed a point common to two
singleton queries would save one witness, even after adding a witness
in \(A\). A point common to a singleton and one member of the pair
would allow a point of \(A\) to hit the other member, again giving
a transversal of size at most \(e\).

Each of the three probabilities lies between \((1-2\eta)/3\) and
\((1+\eta)/3\). If \(\sigma<0\) then \(\eta=0\), and a positive
answer to query 1 alone gives score zero. Thus \(\rho=\sigma\),
proving the inequality. The sum of the three absolute deviations
from \(1/3\) is at most \(4\eta/3\le4\sigma\), since at most two
deviations are positive.

Write \(u_i=e|B_i|/L\), \(U=e|B_1\cup B_2|/L\) and put
\[
 d_i=(1-u_i)_+,\qquad D_-=\sum_{i\ge3}d_i,\qquad
 D_+=\sum_{i\ge3}(u_i-1)_+ .
\]
For \(i=1,2\), prescribe a positive answer on the other member of
the pair. Prescribe negative answers on all short singletons
(\(u_j<1\)) and also on \(i\) if it is short. This selects one
class with cost \(1+D_-+d_i\). Hence
\begin{equation}\label{eq:deficits}
 D_-+d_i\le\sigma-\lgth(1-2\eta)\le6\sigma,\qquad
 U\le1+D_--D_+ .
\end{equation}
The first estimate uses \(-\ln(1-x)\le x/(1-x)\) and
\(\eta\le2\sigma\). The second uses disjointness and \(u([j])\le e\).
Adding the length errors to the symmetric difference cancels
\(u_1+u_2\), giving
\[
 \begin{aligned}
 \sum_i|u_i-1|+2U-u_1-u_2
 &=2(d_1+d_2)+2(U-1)+D_-+D_+\\
 &\le 24\sigma-D_--D_+\le24\sigma.
 \end{aligned}
\]
This proves~\eqref{eq:dist}.

For any pattern, the normalized union of the negative traces differs
from the number of groups with a negative answer by at most \(6\sigma\).
Its deficit is at most \(D_-+\max(d_1,d_2)\), and its excess at most
\(D_++(U-1)_+\le6\sigma\) by~\eqref{eq:deficits} and
\(U\ge u_1\). A pattern involving only singletons has probability
one if it occurs, so admissibility would give score at least \(\delta\).
If just one member of the pair is queried and is negative, the cost
is at most \(6\sigma\) and the probability at most \(2\lambda/3\),
giving negative score. Every remaining positive-probability pattern
selects one class and has cost within \(6\sigma\) of one. This proves
Theorem~\ref{th:local}.\hfill\(\square\)

\begin{example}[The strict threshold]\label{ex:threshold}
For \(e\ge2\) take Example~\ref{ex:sharp} with \(L=30000e^2\).
Transfer one point from \(C_2\) to \(C_1\), so their normalized
sizes become \(1-\delta_e\) and \(1+\delta_e\), respectively.
Choosing the short singleton alone and answering negatively has
score \(\delta_e\) and retains every class. This is maximal. Indeed
the singleton queries together add at most \(\delta_e\) to a score,
and the pair alone contributes at most zero, as one sees by checking
its three patterns and the one-query projections. Thus the assertion
about every nonnegative-score choice requires a strict inequality
at this threshold.
\end{example}

\section{The construction and a four-mark example}\label{sec:example}

We turn to the upper bound. A \emph{scan} of a set means placing
all its singleton queries in the last batch. All decisions about
what to scan use only the answers through round two. We call an
input \emph{compatible} if it gives the observed answers so far.
For a given answer vector we must choose one scan set that works
for every compatible input.

\subsection{A two-batch problem on positive blocks}

Fix \(d\ge2\). We use the constants
\[
 \eps=\frac1{100d^2},\qquad J=100d^4(1+3d).
\]
Here \(\eps m\) is the allowance for a short list of candidates in
one block, and \(J\) is the number of colors used on each part of
a block. Let \(m\) tend to infinity through multiples of \(d!J\).
Let \(z\) be a positive integer of order \(m\), with comparison
constants depending only on \(d\). The word length for an intermediate
block will be \(s=1+\ceil{\lgth m}\).

\begin{proposition}\label{prop:two}
Let \(A_d,A_{d-1},\ldots,A_1\) be disjoint sets of size at most \(mz\).
Each is known to contain a mark, except that a suffix may consist
of empty sets. There is a simultaneous list of at most
\[
                         Wz+(d-1)s+O_d(1)
\]
queries whose answers determine a set \(U\subseteq\bigcup_h A_h\)
of size at most \(m+d\) such that for every compatible input \(F\),
\begin{equation}\label{eq:scan}
       |U\cap F|\ge\min\{d,|F\cap\textstyle\bigcup_h A_h|\}.
\end{equation}
\end{proposition}

Call this list the second batch. We prove the proposition in
Sections~\ref{sec:layout}--\ref{sec:finish}. We partition each block
\(A_h\), \(h\ge2\), into rows. The first block \(A_d\) has \(dz\)
rows of capacity \(m/d\), each queried separately. A typical row
of \(A_h\) has capacity \(m/h\). If all preceding blocks have
yielded exactly one mark each, we still need \(h\) marks at this
block. Thus \(h\) typical rows would exactly use up \(m\) scans.

At a transition from \(A=A_{h+1}\) to \(B=A_h\), the difficult
case is that all marks in \(A\) lie in a known row. We encode each
point of that row by a ternary word. A pair of queries reads the
presence of the two nonzero symbols at one position, with the same
subset of \(B\) included in both. To save queries we use ends of
rows of \(B\), called \emph{tails}, for these subsets. A single tail
will also appear in several column queries. The next example
explains why several columns are useful.

\subsection{A column that can be counted separately}

Take \(d=4\) and consider the transition to \(B=A_3\). Suppose three
rows of \(B\) are positive. Each consists of a body and a tail.
Label their tails \(X,Y,Z\). The first two belong to one group,
the last to another. In table \(a\), put \(X,Y,Z\) in columns
\(0,1,a\), respectively. Each column also has a separate short
row and is queried as a union.
\begin{center}
\begin{tabular}{@{}clll@{}}
\toprule
Table & Column 0 & Column 1 & Column 2\\
\midrule
0 & \(X,Z\) & \(Y\) & \(\varnothing\)\\
1 & \(X\) & \(Y,Z\) & \(\varnothing\)\\
2 & \(X\) & \(Y\) & \(Z\)\\
\bottomrule
\end{tabular}
\end{center}
The entries show only the three tails. Suppose some compatible input
places a mark in \(X\). The first column of table 0 is positive.
On another compatible input, \(Z\) alone could account for this.
Scanning the column and the two rows containing \(Y,Z\) could count
the same mark twice. Instead choose column 0 of table 1. It too is
positive. On every compatible input, either \(X\) or its accompanying
short row supplies a mark. Two more come from the rows containing
\(Y,Z\). The collision in column 1 is harmless. Only the chosen
tail needs to be separated.

\section{Rows, words and shifted columns}\label{sec:layout}

We describe the second queries for each transition with
\(2\le h\le d-1\). For \(d=2\) there are no such transitions.
The last transition to \(A_1\) uses a simpler list in
Section~\ref{sec:finish}. All rows in a block are fixed before the
block is used to encode words for the next transition. This order
of construction needs no answers.

\subsection{Words and one erased coordinate}

Within each row of \(A=A_{h+1}\), assign distinct words in
\(\{0,+1,-1\}^s\) whose coordinates sum to zero modulo three.
The \(3^{s-1}\ge m\) available words suffice. Different rows may
reuse words. With coordinates numbered from 0 to \(s-1\), put
\[
 \chi(x)=\Big(|\supp x|,\sum_{i\in\supp x}i\Big),\qquad
 \calF=\{0,\ldots,s\}\times\{0,\ldots,s^2\}.
\]
We call \(\chi\) the checksum and allow empty classes in \(\calF\).

\begin{lemma}[One erasure]\label{lem:erase}
Suppose all marks of \(A\) are in the same known row and there is
at least one. Erase at most one coordinate. Suppose a word \(x\)
in that row explains, on each remaining coordinate, which of the
two nonzero signs occur among the marks. If every marked word
has checksum \(\chi(x)\), the unique mark is \(x\).
\end{lemma}
\begin{proof}
Every marked word \(y\) has all its unerased nonzero signs allowed
by \(x\). Since the support sizes agree, unequal supports could only
result from moving one nonzero position of \(x\) to the erased
coordinate. This changes the sum of the support indices. Hence the
supports agree. The unerased signs now agree, and the sum modulo
three determines the missing symbol. Words are distinct in the row.
\end{proof}

\subsection{Allocation of points in the next block}

Write \(b=m/h\) for the normal row capacity in \(B=A_h\).
Use one group \((0,i)\) for each position and two groups
\((1,f),(2,f)\) for each checksum \(f\in\calF\). The first
component of a group label is its type. The number of groups is
\[
               N=s+2(s+1)(s^2+1)\le3(s+1)^3.
\]
Each group will have \(H=(s+1)^3\) rows. Put
\[
             D=\floor{m/H}+1,\qquad V=3^d2^s .
\]
These are an upper bound on a tail length and a candidate bound
when at most \(d\) coordinates are hidden, respectively. Both are
\(o_d(m)\). Reserve room for candidates in \(A\) by setting
\begin{align*}
 u_{(0,i)}&=\min\{\floor{\eps m},2^i3^{s-i}\},&
 u_{(\ell,f)}&=V\quad(\ell=1,2),\\
 t_g&=\floor{\frac{b-(h-1)D-u_g}{H}}.&&
\end{align*}
For large \(m\), \(0\le t_g\le D\). Make the following disjoint
rows, allowing any row to be underfilled or empty.
\begin{enumerate}
\item Each group \(g\) has primary rows \(P_{gj}\), \(0\le j<H\),
with a body of capacity \(b\) and a tail \(S_{gj}\) of capacity
\(t_g\). Write \(G_g=\bigcup_j S_{gj}\). Additional plain primary
rows have capacity \(b\) and no tails. Their number is specified
in Section~\ref{sec:finish}.
\item Assign distinct integers \(\nu(g)\) from 0 to \(N-1\).
For each type make \(d\) tables numbered \(a=0,\ldots,d-1\), each
with \((1+3d)H\) columns. In table \(a\) of its type, place \(S_{gj}\)
in column
\begin{equation}\label{eq:shift}
                              j+a\nu(g).
\end{equation}
Use ordinary integer addition. Column numbers start at zero and
\(H+dN\le(1+3d)H\).
\item Give each column of each table its own short row of capacity
\(b-hD-V\). The short rows are disjoint from all primary rows.
A tail placed in several tables still belongs to just one primary
row and counts only once towards capacity.
\end{enumerate}

\begin{lemma}[Separation of a tail]\label{lem:shift}
For a specified tail and at most \(d-1\) other primary rows outside
its group, some table of its type puts it in a column avoiding all
tails of those rows and all other tails of its own group.
\end{lemma}
\begin{proof}
Different types use different tables. Within one group the column
numbers are distinct. For two different groups of the same type
a collision in two tables would imply
\((a-a')(\nu(g)-\nu(g'))=0\). Each other row excludes at most one
table.
\end{proof}

\subsection{The simultaneous queries}

For each intermediate block \(B\), place the following queries in
the second batch.
\begin{enumerate}
\item Query each primary row as a set. Write \(r\) for the number
of positive primary rows.
\item At each position \(i\), query the points of \(A\) having sign
\(+1\) there together with \(G_{(0,i)}\). Also query those having
sign \(-1\) there together with the same \(G_{(0,i)}\).
Let \(T\) consist of the positions where both answers are positive.
\item For each \(f\in\calF\), query the points of \(A\) with
checksum \(f\) together with \(G_{(1,f)}\), and again with
\(G_{(2,f)}\).
\item Query each column, consisting of its short row and all tails
placed there. Also query the union of all short rows in \(B\).
\end{enumerate}
Finally use color queries in each block \(A_h\), \(h\ge2\).
The primary rows form one part. The short rows of each table form
one further part. There are at most \(1+3d\) parts, just one in
\(A_d\). In each row cycle through \(J\) colors. For each part
and each color, query all points of that color in the part.

\subsection{What can be read from one block alone}\label{sec:colors}

A \emph{short list} for a block contains all its marks on every
compatible input and has size at most \(\eps m\). Consider the
positive primary rows and, in each table, the short rows of positive
columns. These are the candidate rows. They cover all marks, but
the short row of a positive column could be unmarked.

\begin{enumerate}
\item If \(r\ge h\), we have \(h\) positive primary rows.
Their full scan might exceed \(m\). We handle this case separately
below. In \(A_d\) there are no tails, so \(d\) such rows fit.
\item If \(r<h\) and some table has at least \(h\) positive columns,
discard the columns containing tails of positive primary rows.
There are at most \(r\) discarded columns. Select \(h-r\) of the
remaining positive columns. Their short rows and the \(r\) positive
primary rows give \(h\) marks, with total scan size at most
\begin{equation}\label{eq:shortrows}
            r(b+D)+(h-r)(b-hD-V)\le m-V .
\end{equation}
\item Otherwise each part has fewer than \(h\) candidate rows. If a
part has at least \(h\) positive colors, scanning its candidate rows
gives \(h\) marks at cost at most \((h-1)(b+D)\). If none does,
intersect the candidate rows in each part with its positive colors.
This gives a short list, since the size is at most
\[
          (1+3d)(h-1)^2\ceil{m/J}\le\eps m
\]
for sufficiently large \(m\). In the first block take \(h=d\),
\(b=m/d\) and no tails or tables.
\end{enumerate}

When a short list is obtained in a nonempty block, we can either
guarantee two marks or confine all marks to one known row.
Indeed two positive primary rows suffice for two marks, as do one
such row and a positive union of short rows. If \(r=0\), all tails
are clear and the column answers are exactly the short-row answers.
In the remaining cases all marks lie in a known row and \(r\le1\).

\section{Decoding the transitions}\label{sec:decode}

In what follows, adding a set to the scan means taking a union with
the scan sets already chosen. We never consult any scan results.
All tests for the existence of a compatible input are finite. Fix
orders to break ties in every choice.

\subsection{When an extra mark is guaranteed}

Suppose we reach \(A_j\) with at most \(j-1\) marks still needed.
Earlier choices have added only short lists or already located
points. In any of the first two cases of Section~\ref{sec:colors}
take \(j-1\) of the guaranteed positive rows. In the many-color
case take all candidate rows of the indicated part. In each case
we can finish, because
\[
             (j-1)(m/j+D)+d\eps m\le m
\]
for large \(m\) and \(2\le j\le d\). Here \(D=\floor{m/(s+1)^3}+1\)
also bounds the tails in all the other blocks. The previously
located individual points use at most \(d\) additional scans.

If these cases do not apply, add the short list, preserving every
mark in this block. For a nonempty block we have gained at least one
mark, so the same rule applies at the next block. At a nonempty
\(A_2\) a single mark suffices. If we encounter an empty block, all
later blocks are empty. In this case all marks have been preserved.
The count of marks needed here and below is an upper bound based
on guarantees from the second answers.

\subsection{The state with no extra mark}

If \(A_d\) is empty we are done. Otherwise apply
Section~\ref{sec:colors} to it. Either we finish, or we obtain a
short list. If two marks are guaranteed, add the list and use the
preceding rule. Otherwise we reach the following state, initially
with \(h=d-1\).
\begin{quote}
Each earlier block has exactly one mark and it has been located.
The block \(A=A_{h+1}\) is positive, its marks all lie in one known
row, and a short list is available. We need \(h+1\) marks in \(A\)
and the remaining blocks, or all of them if fewer exist.
\end{quote}
If \(h=1\), proceed to Section~\ref{sec:finish}. For \(h\ge2\)
let \(B=A_h\). If \(B\) is empty, add the short list for \(A\)
and finish. If there is no compatible input with exactly one mark
in \(A\), add its list and use the extra-mark rule at \(B\).

Otherwise fix one compatible input with exactly one mark \(x\) in
\(A\), called a \emph{singleton explanation}. We will use this
input to choose scans. At this point we cannot assume that the
true input contains \(x\).

Recall that \(r\) counts positive primary rows of \(B\), and \(T\)
is the set of positions with two positive answers. In the singleton
explanation each \(i\in T\) requires a mark in \(G_{(0,i)}\).
Different such positions require different primary rows, so
\(|T|\le r\). Outside \(T\), the tails of that position group
are clear on all compatible inputs. Each marked word there has
symbol zero or the sole observed nonzero sign, if any. We use two
candidate lists in the known row of \(A\).
\begin{itemize}
\item If \(|T|\le d\), use all positions outside \(T\). At most
\(3^{|T|}2^{s-|T|}\le V\) candidates remain.
\item If \(i\) is the first position in \(T\), use the \(i\)
preceding coordinates and intersect with the short list. This
leaves at most \(\min(\floor{\eps m},2^i3^{s-i})=u_{(0,i)}\)
candidates.
\end{itemize}
Both lists preserve all marks of \(A\) whenever used.

\subsection{Fewer than the requested number of positive primary rows}

Let \(r<h\). If we can obtain \(h\) marks directly in \(B\)
by~\eqref{eq:shortrows} or the many-color case, we have room for
the \(V\)-bound list in \(A\). Indeed \((h-1)(b+D)+V\le m\)
for large \(m\). This finishes the scan. Otherwise we have a short
list for \(B\). If two marks are guaranteed in \(B\), add both
short lists. Together they give at least three marks, leaving
at most \(h-2\) required at \(A_{h-1}\). Finish if \(h=2\), and
otherwise use the extra-mark rule.

It remains that all marks of \(B\) lie in one known row. Now
\(r\le1\) and \(|T|\le1\). At most one of the two checksum copies
can be affected by a tail of the positive primary row. Choose an
unaffected copy by its type. The singleton explanation implies
that the only positive answer in it is for \(\chi(x)\). All actual
marks of \(A\) have this checksum. Lemma~\ref{lem:erase} identifies
\(x\) as the unique mark in \(A\) on every compatible input. Add
\(x\) and pass to \(B\) in the same state, decreasing \(h\) by one.

\subsection{At least the requested number of positive primary rows}

Suppose \(r\ge h\). Our aim is to finish in \(A\cup B\) without
scanning \(h\) extended rows in full. Select a group \(g\), if
possible, by the following rules.
\begin{enumerate}
\item If \(T\ne\varnothing\), take its first position \(i\) and
\(g=(0,i)\). If \(G_g\) has no mark, both signs come from \(A\),
so \(A\) has at least two marks. Use the prefix list of size at
most \(u_g\).
\item If \(T=\varnothing\) and a checksum query with
\(f\ne\chi(x)\) is positive, take its group. The position answers
force any singleton explanation in \(A\) to use \(x\). Hence if
\(G_g\) has no mark, \(A\) again has at least two. Use the list
of size at most \(V=u_g\).
\end{enumerate}
When a group is selected, \(G_g\) is hit in the fixed singleton
explanation. The list for \(A\) and \(G_g\) together give at least
two marks on every compatible input.

\paragraph{At least \(h-1\) positive primary rows outside the selected group.}
Scan the list, \(G_g\), and \(h-1\) such rows. These are disjoint
sets. Their total size is at most
\begin{equation}\label{eq:groupbudget}
           u_g+[b-(h-1)D-u_g]+(h-1)(b+D)=m.
\end{equation}

\paragraph{At most \(h-2\) positive primary rows outside the selected group.}
In the singleton explanation choose a hit tail \(S_{gj}\) in \(G_g\).
Use Lemma~\ref{lem:shift} to isolate it from all other positive
primary rows. Its column query is positive. Every compatible input
must place a mark either in \(S_{gj}\) or in the short row of that
column. Indeed all the other tails there belong to negative rows.

Each position in \(T\) uses a distinct position group in the singleton
explanation. At most one of them uses \(g\), and the rest require
positive rows outside \(g\). Thus \(|T|\le h-1\le d\). Scan the
\(V\)-bound list in \(A\), that one short row, \(S_{gj}\), and
any \(h-1\) positive primary rows other than \(P_{gj}\). The list
gives one mark, the column gives another and the remaining rows
give \(h-1\) more, all distinct. Their size bound is
\begin{equation}\label{eq:columnbudget}
                 V+(b-hD-V)+D+(h-1)(b+D)=m .
\end{equation}

\paragraph{No group was selected.}
There are no doubly positive positions, and all positive checksum
answers point to \(\chi(x)\). Each marked word necessarily gives
a positive answer at its own checksum. By Lemma~\ref{lem:erase},
\(x\) is the unique mark of \(A\). All position tails are clear,
and in each checksum type only one group can have hit tails. If
some compatible input hits a tail, use its column in table 0.
No other tail in this column can be hit on any compatible input.
The scan in~\eqref{eq:columnbudget} works again. If no compatible
input hits a tail, scan the bodies of any \(h\) positive primary
rows, of total size at most \(hb=m\), and add the located point \(x\).

All transitions either finish, pass to the extra-mark rule, or
locate a unique point and pass to the next block. A scan that
finishes with fewer than the requested number of marks has kept
every mark in the given blocks.

\section{The last transition and the cost}\label{sec:finish}

\subsection{The last two blocks}

In the state with \(h=1\), all marks in \(A_2\) lie in one known
row and there is at least one. We require two marks in \(A_2\cup A_1\)
or all of them if fewer exist. The following queries are already
in the second batch. Within each row of \(A_2\) assign distinct
ternary words of length \(q=s-1=\ceil{\lgth m}\), now without the
sum constraint. Use the following disjoint groups in \(A_1\), filling
them up to capacity in order and allowing empty groups.
\begin{enumerate}
\item Each position \(0\le i<q\) has a group of capacity
\(m+1-\min(m,2^i3^{q-i})\). Combine this group in two queries
with the two signs at that position in \(A_2\).
\item Each weight \(0\le f<q\) has a group of capacity
\(m+1-\min(m,2^q)\). Combine it in one query with all points of
\(A_2\) whose word has exactly \(f\) nonzero coordinates.
\item Divide the rest into plain groups of size at most \(m\),
querying each separately.
\end{enumerate}

If some position has two positive answers, take the first such
position \(i\). Scan its group and the candidates in the row from
the preceding coordinates. There are at most \(\min(m,2^i3^{q-i})\)
candidates. If the group is clear, the two signs require two points
in \(A_2\). Otherwise each block supplies a mark.

If no position has two positive answers, every position group is
clear. Read the word consisting of the observed nonzero signs,
using zero elsewhere. If its weight is \(t\), all marked words have
weight at most \(t\), and at most \(\min(m,2^q)\) candidates remain.
If a weight query for \(f<t\) is positive, scan its group and these
candidates. If the group is clear, a word of smaller weight occurs
and cannot produce the observed word alone. Again there are two marks.

Otherwise all marked words have weight \(t\), hence agree with
the observed word. Add the unique located point. A positive plain
group or a positive weight query with weight different from \(t\)
now gives a group in \(A_1\) to scan for a second mark. If there is
none, scan the weight-\(t\) group if it exists. It contains every
possible mark of \(A_1\). This also works when \(A_1\) is empty.
Each branch uses at most \(m+1\) scans including the point in \(A_2\).
Together with previously located points this fits \(m+d\).

\subsection{Capacity of the intermediate blocks}

For each \(2\le h\le d-1\) the number of short rows in \(A_h\) is
\(R=3d(1+3d)H\). The position allowances, checksum allowances and
rounding losses satisfy
\[
 \sum_i u_{(0,i)}\le3(3^s-2^s)=O(m),\qquad
 (N+R)V=o_d(m),\qquad HD=O(m).
\]
Here \(3^s\le9m\), \(2^s=O(m^{\lgth 2})\), and \(N,R=O_d(H)\).
The tails together have almost as much capacity as \(N\) normal
rows. Indeed
\begin{align*}
 0\le Nb-\sum_g Ht_g
 &\le N((h-1)D+H)+\sum_g u_g=O_d(m),\\
 R(hD+V)&=O_d(m).
\end{align*}
The second line bounds the short-row losses. Use
\(hz+C_d-NH-R-N\) plain primary rows with a sufficiently large
integer \(C_d\) depending only on \(d\). This count is nonnegative
for large \(m\) since \(NH+R+N=O_d((\ln m)^6)=o_d(z)\).
All bodies, short rows and tails thus have capacity at least
\((hz+C_d)b-O_d(m)\ge mz\). This justifies the allocation.

The primary rows and columns cost \(hz+C_d-N\) queries. The
position and checksum groups cost \(N+s\) queries. The colors and
union of short rows cost \(O_d(1)\). The total for this transition
is \(hz+s+O_d(1)\).

For \(A_1\), the \(2q\) special groups hold at least \(2qm-18m\)
points. Indeed their total allowances are bounded by
\(3\cdot3^q+q2^q\le6\cdot3^q\le18m\). Here \(q(2/3)^q\le3\),
for instance by summing the geometric series. Thus at most
\(z-2q+18\) plain groups suffice for large \(m\). The special groups
cost \(3q\) queries, giving at most \(z+q+18\) in all. Including the
first block, the second list costs
\[
 dz+\sum_{h=2}^{d-1}(hz+s)+(z+s)+O_d(1)=Wz+(d-1)s+O_d(1).
\]
This proves Proposition~\ref{prop:two}.\hfill\(\square\)

\subsection{Balancing the three batches}

Recall the baseline batch size \(p=(Wn)^{1/3}\) with
\(W=\binom{d+1}2\). Take \(m\) to be the smallest multiple of
\(d!J\) at least \(p+\frac{d-1}3\lgth p\) and put \(z=\ceil{n/m^2}\).
Thus \(z\) is of order \(m\) for fixed \(d\). The first batch
partitions the universe into at most \(m\) blocks of size at most
\(mz\), querying each block. Keep any \(d\) positive blocks if
there are that many. Otherwise keep all positive blocks and append
empty blocks. In the former case at least \(d\) marks are retained,
in the latter every mark. Use Proposition~\ref{prop:two} and scan
\(U\). By~\eqref{eq:scan} we can return \(d\) marks or correctly
report insufficiency.

The second batch has size at most
\[
 \frac{p^3}{m^2}+(d-1)\lgth m+O_d(1)
         =p+\frac{d-1}3\lgth p+O_d(1).
\]
Indeed \(m-p=\frac{d-1}3\lgth p+O_d(1)\) and
\(p^3/m^2=p-2(m-p)+O((m-p)^2/m)\). The first and last batches
satisfy the same estimate. This proves both upper bounds in
Theorem~\ref{th:main}.\hfill\(\square\)

\section{Remainders and further questions}

\begin{corollary}\label{cor:width}
For each fixed \(d\ge2\), neither remainder in~\eqref{eq:two}
eventually lies in a fixed interval of length less than one.
In particular neither converges.
\end{corollary}
\begin{proof}
Along \(n=W^2k^3\) we have \(p=Wk\). Subtracting just the leading
term from either optimum leaves an integer \(b_k\). If
\(b_k-c\lgth(Wk)\) eventually lies in \([u,v]\) with \(v-u<1\),
where \(c=d-1\) or \(c=(d-1)/3\), then eventually
\[
             b_{k+1}-b_k\le v-u+c\lgth(1+1/k)<1 .
\]
Thus \(b_k\) is eventually nonincreasing, contradicting
\(b_k\ge u+c\lgth(Wk)\to\infty\).
\end{proof}

This obstruction comes from integrality alone. It leaves open the
size of the fluctuations beyond unit width. In the construction,
the number of colors and the divisibility conditions depend on \(d\),
so the bounds here give no uniform remainder for growing \(d\).
A further question is the second term when the number of rounds is
fixed at four or more and at least three marks are requested. The
proof of Theorem~\ref{th:local} uses a single bound on the union
of outside traces, supplied here by the last batch. With several
rounds left, an analogue would have to account for the different
costs of searching the remaining sets.

\section*{Formal verification}

The accompanying Lean 4.37.1 sources use Mathlib v4.37.1. Start with
\nolinkurl{anc/Audit.lean} for the build instructions, definitions and
statements. The model quantifies over all subsets of a finite type.
The assertions \nolinkurl{ReaderAudit.same_game} and
\nolinkurl{ReaderAudit.same_obligation} relate plans and their
correctness condition to a description by decision trees.

\begin{center}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration\\
\midrule
Theorem~\ref{th:main}, asymptotic formulas & \nolinkurl{Many.second_term}\\
One plan for both upper bounds & \nolinkurl{Many.strategy}\\
Three-round lower bounds & \nolinkurl{SearchLib.three_round_lower}\\
Theorem~\ref{th:local}, maximum score & \nolinkurl{SearchLib.Stability.maximum}\\
Theorem~\ref{th:local}, stability & \nolinkurl{SearchLib.Stability.radius}\\
Theorem~\ref{th:structure}, near-optimal strategies & \nolinkurl{Many.Stages.attain}\\
Proposition~\ref{prop:two}, scan guarantee & \nolinkurl{Many.two}\\
Corollary~\ref{cor:width}, integer fluctuations & \nolinkurl{Many.unit_width}\\
\bottomrule
\end{tabular}
\end{center}

The formal proofs establish the statements using their own intermediate
estimates. In particular the local stability proof passes from integer
weights to real weights by approximation. The lower bound uses a finite
induction with explicit thresholds. The construction reserves space
for integer costs before choosing \(z\), and verifies \(m^2z\ge n\)
by a cubic identity. The proofs above use real estimates directly.
The supplement includes portions of the search libraries
from~\cite{first,two}, with related modules combined.

\paragraph{Contributions and use of AI.}
The author selected the research direction and scope and has checked
and understood the problem, the main conclusions and some examples.
OpenAI Codex carried out most of the research, developed the construction
and proofs, searched the literature, ran finite checks, wrote and tested
the Lean formalization, and drafted and revised the manuscript.
The author's review of the proofs and Lean code is incomplete.

\paragraph{License.}
This paper and its Lean supplement are licensed under
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.


\begin{thebibliography}{9}
\small\raggedright
\bibitem{ge}
S. Behnezhad,
Improved analysis of EDCS via Gallai--Edmonds decomposition,
\ax{2110.05746v1} (2021).

\bibitem{partial}
N.~H. Bshouty,
A tight scale-locality bound for partial detection in non-adaptive
group testing, \ax{2608.11858v1} (2026).

\bibitem{bh}
N.~H. Bshouty and C.~A. Haddad-Zaknoon,
On detecting some defective items in group testing,
\emph{J. Comb. Optim.} \textbf{51} (2026), article 53.
\doi{10.1007/s10878-026-01394-8}.

\bibitem{gv}
D. Gerbner and M. Vizer,
Rounds in a combinatorial search problem,
\emph{Discrete Appl. Math.} \textbf{276} (2020), 60--68.
\doi{10.1016/j.dam.2019.11.016}.
We use \ax{1611.10133v1} (2016).

\bibitem{kat}
G.~O.~H. Katona,
Finding at least one excellent element in two rounds,
\emph{J. Statist. Plann. Inference} \textbf{141} (2011), 2946--2952.
\doi{10.1016/j.jspi.2011.03.019}.
\href{https://real.mtak.hu/21052/}{Author manuscript, REAL 21052}.

\bibitem{first}
W. Wang,
Finding several excellent elements in a bounded number of rounds,
\href{https://hexagonmath.org/abs/2701.00727v1}{Hexagon 2701.00727v1}
(2027).

\bibitem{two}
W. Wang,
The second term in bounded-round search for two excellent elements,
\href{https://hexagonmath.org/abs/2701.02501v1}{Hexagon 2701.02501v1}
(2027).

\bibitem{west}
D.~B. West,
A short proof of the Berge--Tutte Formula and the Gallai--Edmonds
Structure Theorem,
\emph{European J. Combin.} \textbf{32} (2011), 674--676.
\doi{10.1016/j.ejc.2011.01.009}.
\end{thebibliography}
\end{document}